\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\lean}[1]{{\small\path{#1}}}
\title{A Bipartite Graph with a Nonunimodal Acyclic Polynomial}
\author{Yuran Xiu\\IIIS, Tsinghua University\\
\texttt{xiuyr23@mails.tsinghua.edu.cn}}
\hypersetup{pdfauthor={Yuran Xiu}}
\date{14 October 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a bipartite graph on 230 vertices whose acyclic polynomial,
which enumerates vertex subsets inducing forests, is not unimodal.
This answers Question~3.3 of Barton, Brown, and Pike negatively.
The graph has a common set of 50 vertices and 15 branches, each with
two sets of six vertices. A partition according to the number of
selected common vertices gives a three-term formula for the complete
induced-forest polynomial. Its coefficients have a strict descent from
degree 62 to degree 63 and a later strict ascent from degree 66 to
degree 67. The actual graph, the unrestricted subset-counting formula,
and the exact inequalities have been checked in Lean.
\end{abstract}

\section{The question and the construction}
For a finite simple graph $G$, let
\begin{equation}\label{eq:definition}
 A(G,x)=\sum_{\substack{S\subseteq V(G)\\G[S]\text{ is a forest}}}x^{|S|}
       =\sum_{j=0}^{|V(G)|}a_j(G)x^j.
\end{equation}
The polynomial counts vertex subsets, rather than edge subsets or
spanning forests. Its coefficients are \emph{unimodal} if some
index $m$ satisfies
$a_0\leq\cdots\leq a_m\geq a_{m+1}\geq\cdots\geq a_{|V(G)|}$.
The convention is weak unimodality, allowing repeated coefficients.

Barton, Brown, and Pike ask in Question~3.3 of the published version
of~\cite{BBP} whether $A(G,x)$ is unimodal for every bipartite graph.
We give an explicit negative answer.

For positive integers $a,b,c,t$, define $G(a,b,c,t)$ as follows.
Take mutually disjoint sets
\[
 R,\ M_1,\ldots,M_t,\ L_1,\ldots,L_t,
 \qquad |R|=c,\ |M_i|=a,\ |L_i|=b.
\]
Join every vertex of $M_i$ to every vertex of $R\cup L_i$, and
include no other edges. Thus
\begin{equation}\label{eq:shores}
 R\cup\bigcup_{i=1}^t L_i\quad\text{and}\quad
 \bigcup_{i=1}^t M_i
\end{equation}
are bipartition classes. The graph has $c+t(a+b)$ vertices and
$ta(c+b)$ edges.

\begin{theorem}\label{thm:main}
The bipartite graph $G(6,6,50,15)$ has 230 vertices and 5040 edges,
with bipartition classes of sizes 140 and 90. Its acyclic polynomial
is not unimodal.
\end{theorem}

We will derive a formula for the whole family and then give exact
integer inequalities for this witness. No minimum-order assertion is
made, and no assertion about root locations is needed.

\section{An induced-forest criterion}
Fix a selected vertex subset $S$. Write
\[
 q=|S\cap R|,\qquad m_i=|S\cap M_i|,\qquad
 \ell_i=|S\cap L_i|.
\]
A complete bipartite graph $K_{u,v}$ is a forest if and only if
$u\leq1$ or $v\leq1$. If $u,v\geq2$, it contains a four-cycle;
otherwise it is a star or an edgeless graph.

\begin{lemma}\label{lem:criterion}
The graph induced by $S$ is a forest precisely in the following cases:
\begin{enumerate}
\item $q=0$, and for every $i$, $m_i\leq1$ or $\ell_i\leq1$;
\item $q=1$, and for every $i$, $m_i\leq1$ or $\ell_i=0$;
\item $q\geq2$, and $\sum_i m_i\leq1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $q=0$, the selected graph is the disjoint union of
$K_{m_i,\ell_i}$, so the complete-bipartite criterion applies to
each branch independently.

For $q=1$, the branches meet at the single selected vertex of $R$.
Any simple cycle must lie in one branch: a cycle passing between
branches would need to revisit that common vertex. The branch
containing $M_i,L_i$, and the common vertex is
$K_{m_i,\ell_i+1}$. It is a forest exactly when $m_i\leq1$ or
$\ell_i=0$, giving the second condition.

For $q\geq2$, any two selected vertices in $\bigcup_i M_i$,
whether or not in the same branch, form a four-cycle with two
selected vertices of $R$. Hence at most one vertex from all the
$M_i$ together can be selected. Conversely, with at most one such
vertex, the selected graph consists of a star and isolated vertices.
It is therefore a forest. This proves both necessity and sufficiency
in all cases.
\end{proof}

\section{The exact polynomial}
Define
\begin{align}
 B(x)&=(1+ax)(1+x)^b+\bigl((1+x)^a-1-ax\bigr)(1+bx),\nonumber\\
 C(x)&=(1+ax)(1+x)^b+(1+x)^a-1-ax,\label{eq:BCQ}\\
 Q(x)&=(1+x)^c-1-cx.\nonumber
\end{align}

\begin{proposition}\label{prop:formula}
For every positive $a,b,c,t$,
\begin{equation}\label{eq:formula}
 A(G(a,b,c,t),x)
 =B(x)^t+cxC(x)^t+Q(x)(1+atx)(1+x)^{bt}.
\end{equation}
\end{proposition}
\begin{proof}
Use the three cases of Lemma~\ref{lem:criterion}. If $q=0$, the
generating polynomial for one branch is $B$: selecting zero or one
vertex of $M_i$ permits an arbitrary subset of $L_i$, giving
$(1+ax)(1+x)^b$; selecting at least two vertices of $M_i$ permits
zero or one vertex of $L_i$, giving the other term. These options
are disjoint. Branches are disjoint, so their contribution is $B^t$.

If $q=1$, the selected common vertex contributes $cx$. In each
branch, selecting at most one middle vertex still permits any subset
of $L_i$, whereas selecting two or more middle vertices forces
$L_i$ to be empty. This gives $C$ per branch and $cxC^t$ overall.

For $q\geq2$, the common-vertex choices give $Q$. At most one of
the $at$ middle vertices is selected, giving $1+atx$, and all
$bt$ vertices in the $L_i$ can be chosen freely, giving
$(1+x)^{bt}$. Multiplication counts the choices by total cardinality.
Adding the three disjoint cases proves the formula for every
coefficient, including the empty subset and all zero coefficients.
\end{proof}

For $a=b=6$, the two branch polynomials are
\begin{align}
 B(x)&=1+12x+66x^2+220x^3+270x^4+192x^5+74x^6+12x^7,
       \label{eq:B}\\
 C(x)&=1+12x+66x^2+130x^3+150x^4+102x^5+38x^6+6x^7.
       \label{eq:C}
\end{align}
Taking $c=50$ and $t=15$ in \eqref{eq:formula} gives the fully
specified polynomial
\begin{equation}\label{eq:witness}
 A(G,x)=B(x)^{15}+50xC(x)^{15}
       +\bigl((1+x)^{50}-1-50x\bigr)(1+90x)(1+x)^{90}.
\end{equation}
The three summands have degrees 105, 106, and 141 respectively, and
their leading coefficients are positive. Thus $A(G,x)$ has degree
141, with coefficients 142 through 230 equal to zero.

\section{The coefficient obstruction}
Exact expansion of \eqref{eq:witness} gives the following four
coefficients; they are displayed in full to make the obstruction
independently reproducible.
\begin{center}
\small
\begin{tabular}{cr}
\toprule
$j$ & $a_j(G)$\\
\midrule
62 & 9123216381063631302887063705400567361247760\\
63 & 9073337824390668447443149884464189449688960\\
66 & 8868418977379140826474515610686710306988855\\
67 & 8903285435871416312212086814708156560116100\\
\bottomrule
\end{tabular}
\end{center}
In particular,
\begin{align*}
 a_{62}-a_{63}&=49878556672962855443913820936377911558800>0,\\
 a_{67}-a_{66}&=34866458492275485737571204021446253127245>0.
\end{align*}
If the coefficients were unimodal, the first inequality would force
the mode to be at most 62, whereas the second would force it to be
at least 67. This is impossible and proves Theorem~\ref{thm:main}.

For an explicit coefficient-reproduction procedure, let $b_j=[x^j]B$
and $c_j=[x^j]C$ be given by \eqref{eq:B}--\eqref{eq:C}, and define
\[
 u_{0,j}=v_{0,j}=\begin{cases}1&j=0,\\0&j\ne0,\end{cases}
 \qquad
 u_{r+1,j}=\sum_{i=0}^7b_i u_{r,j-i},\quad
 v_{r+1,j}=\sum_{i=0}^7c_i v_{r,j-i}.
\]
Terms with indices outside the polynomial support are zero. Using
$\binom{90}{s}=0$ for $s\notin[0,90]$, formula~\eqref{eq:witness}
is equivalently the integer recurrence
\begin{equation}\label{eq:coeff}
 a_j=u_{15,j}+50v_{15,j-1}
 +\sum_{r=2}^{50}\binom{50}{r}
       \left(\binom{90}{j-r}+90\binom{90}{j-r-1}\right).
\end{equation}
It computes the displayed coefficients using only addition and
multiplication of integers. No numerical approximation or extrapolation
from small graphs is involved.

\section{Formal verification and reproducibility}
The project \lean{bipartite-forest-counterexample} contains the
actual graph on 230 vertices. The file \lean{WITNESS.json} also
lists its two shores, all 5040 edges, and all 231 coefficients
including trailing zeros. The Lean declaration
\lean{Target21.counting_bridge} proves the unconditional equivalence
between the actual induced-forest subset count and the formula for
the witness. Together with the exact coefficient identities, it gives
\lean{Target21.question33_counterexample} and
\lean{Target21.question33_negative}. The finite sequence on
indices $0,\ldots,230$ and its zero-padded extension are both covered.
The ordinary family formula in Proposition~\ref{prop:formula} is
proved above; the formal completion claim is for the concrete graph
and the resulting negative answer to the universal source question.

The 12-module build uses Lean 4.27.0 and mathlib revision
\lean{a3a10db0e9d66acbebf76c5e6a135066525ac900}, with all
dependency revisions pinned in \lean{lake-manifest.json}. After
provisioning those dependencies, run
\texttt{\small python3 scripts/verify.py --packages /path/to/packages}.
Saved successful build, statement-match, and transitive axiom-audit
records are identified in \lean{verification/result.json}.
The final endpoints use only \lean{propext}, \lean{Classical.choice},
and \lean{Quot.sound}. They use no proof placeholders, additional
mathematical axioms, or native-computation certificates. The pinned
compiler and cached library proof objects are part of the trust
boundary. Formal verification checks these mathematical declarations,
not the prose or bibliographic priority of the manuscript.


\begin{thebibliography}{9}
\bibitem{BBP}
C. Barton, J. I. Brown, and D. A. Pike,
\emph{Acyclic polynomials of graphs}, Australas. J. Combin.
\textbf{82}(2) (2022), 146--181.
\url{https://ajc.maths.uq.edu.au/pdf/82/ajc_v82_p146.pdf}.
\end{thebibliography}
\end{document}